\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsthm,mathtools,amssymb,booktabs,array,longtable,enumitem,needspace}
\usepackage{tikz}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{colorlinks=true,allcolors=black,pdfborder={0 0 0},pdfauthor={},pdftitle={Borodin's cyclic colouring bound for large maximum face size},pdflang={en-CA}}
\definecolor{ink}{gray}{0}
\definecolor{teal}{gray}{0}
\definecolor{tint}{gray}{.93}
\setlist{topsep=4pt,itemsep=3pt}
\newcommand{\projectpart}[2]{\par\Needspace{11\baselineskip}\bigskip\refstepcounter{part}\label{part:#1}%
\pdfbookmark[0]{Part \thepart. #2}{pp-#1}%
{\noindent\small\sffamily PART \thepart\par}\smallskip
{\noindent\LARGE\bfseries #2\par}\medskip
\setcounter{section}{0}\setcounter{subsection}{0}\setcounter{equation}{0}\setcounter{table}{0}\setcounter{figure}{0}}
\renewcommand{\theHsection}{\arabic{part}.\arabic{section}}

\newtheorem{noteatheorem}{Theorem}[section]
\newtheorem{notealemma}[noteatheorem]{Lemma}

\newtheorem{notebtheorem}{Theorem}[section]
\newtheorem{noteblemma}[notebtheorem]{Lemma}

\begin{document}
\pdfbookmark[0]{Project overview}{overview}
{\noindent\LARGE\bfseries Borodin's cyclic colouring bound\\for large maximum face size\par}\medskip
{\noindent\small Offered by Jonathan A. Noel, University of Victoria\par}\bigskip
\noindent A cyclic colouring assigns different colours to any two vertices on the same face of a plane graph. If the largest face has $D$ distinct vertices, Borodin conjectured that $\lfloor 3D/2\rfloor$ colours suffice. Part~I gives a proposed proof for every $D\ge19{,}646$. Part~II treats subdivisions and Part~III gives small polyhedral examples.\par\medskip
\noindent\textbf{Invitation to form a team.} I am giving this draft away under \href{https://creativecommons.org/publicdomain/zero/1.0/}{\underline{CC0}}. If you check, develop and write up the proof, you are welcome to publish the resulting paper under your own names. A personal acknowledgement to me is optional. Before starting, please visit \href{https://proofsandpeople.org/\#P000016}{\underline{Proofs and People project P000016}} to join the team or volunteer to coordinate it. That way others working on the problem can find you. The project page also links to the programs and data for the examples.\par\medskip
\noindent\textbf{AI provenance.} ChatGPT 6 Astra Ultra proposed the argument and wrote the mathematical text in response to research questions and follow-up prompts on 9~November~2026. The project record lists no independent human verification. The proof in Part~I is independent of the finite computations.\par

\section*{Contents}
\begin{enumerate}[label=\Roman*.,leftmargin=*,itemsep=2pt,topsep=2pt]
\item \hyperref[part:a]{The large-face theorem} \dotfill\ \pageref{part:a}
\item \hyperref[part:b]{Subdivisions and special cases} \dotfill\ \pageref{part:b}
\item \hyperref[part:c]{Small polyhedral examples} \dotfill\ \pageref{part:c}
\end{enumerate}

\begingroup

\projectpart{a}{The large-face theorem}
\smallskip
\noindent
The proposed proof claims that every plane graph of maximum face size $D\ge19{,}646$ has a cyclic colouring with at most $\lfloor3D/2\rfloor$ colours. The argument is independent of computation. A three-face reduction limits the number of vertices supported on pairs of three faces in a minimum counterexample. We represent the remaining colouring problem as edge colouring a planar multigraph together with a sparse graph of additional conflicts. An equitable partition of the parallel edge classes permits a colouring with $5D/4+O(\sqrt D)$ colours under the three-face bound. The cutoff follows from a numerical inequality; the draft makes no claim that it is best possible.

\section{The conjecture}
A cyclic colouring of a plane graph assigns distinct colours to distinct vertices on any common face, including the outer face. The size of a face is the number of distinct vertices incident with it. Write $\chi_c(G)$ for the least number of colours in a cyclic colouring. Ore and Plummer introduced cyclic colouring \cite{src9}. For $D\ge3$, Borodin conjectured \cite{src10,src11} that $\chi_c(G)\le\lfloor3D/2\rfloor$ whenever the maximum face size is $D$. The subdivided triangular prisms of Plummer and Toft show why the factor $3/2$ is sharp \cite{src8,src7}. The authors of the maximum-face-size 16 and 17 paper distinguish Borodin's conjecture for plane graphs from the $D+2$ conjecture for $3$-connected plane graphs \cite{src5}.

\begin{noteatheorem}\label{a-main}
If $G$ is a plane graph with maximum face size $D\ge19{,}646$, then $\chi_c(G)\le\lfloor3D/2\rfloor$.
\end{noteatheorem}

The bound is known for $D=3,4,6$ \cite{src6}. Amini, Esperet and van den Heuvel obtained $(3/2+o(1))D$, also for cyclic list colouring, using an edge-colouring reduction and Kahn's theorem \cite{src1}. Here we use common palettes of ordinary colours. The proof of Theorem~\ref{a-main} ends in Section~\ref{a-large}. The explicit threshold comes from the inequality at the end of Section~\ref{a-large}; no numerical search enters its proof.

\paragraph{Closest results and sources of the approach.}
The order of the quantifiers matters. For every fixed $\varepsilon>0$, the theorem of Amini, Esperet and van den Heuvel gives $(3/2+\varepsilon)D$ colours for sufficiently large $D$ \cite[Corollary~1.10 in the arXiv version]{src1}. The extra $\varepsilon D$ colours cannot be removed by rounding. Borodin and Woodall proved $D+1$ for $3$-connected plane graphs with $D\ge122$ \cite{src12}; Enomoto, Hor\v{n}ák and Jendrol' lowered the threshold to $60$ \cite{src13}. The sharp subdivided prisms need not be $3$-connected. For general plane graphs Borodin, Sanders and Zhao and then Sanders and Zhao improved the unrestricted upper bound \cite{src2,src14}. Borodin, Broersma, Glebov and van den Heuvel bounded the number of colours in terms of the maximum intersection of two faces \cite{src15}. Jendrol' and Soták derived exact instances for subdivisions, including when $D$ is large compared with the longest subdivided edge \cite[Theorem~4 and Corollaries~1--3]{src7}. Czap, Hor\v{n}ák and Jendrol' survey these threads \cite{src11}.

The use of a multigraph edge-colouring problem for overlapping local colour constraints has direct precedents. Havet, van den Heuvel, McDiarmid and Reed used it for squares of planar graphs \cite{src16}; Amini, Esperet and van den Heuvel adapted it to cyclic list colouring and used Kahn's asymptotic list-edge-colouring theorem \cite{src1,src17}. Jendrol' and Soták explicitly encode subdivision vertices by edges joining the two incident faces \cite[Section~6]{src7}. The argument to check here combines a Hall extension on three specified faces with a representation of all vertices by multigraph edges, a count of the conflicts this representation omits, and cyclic shifts of groups to repair those conflicts. The proposed improvement is the exact large-$D$ conclusion. The team should check this combination against earlier work as well as verify the proof.

\section{What three faces can support}
A disconnected embedding may be connected by adding bridges between components across common faces. Such a bridge preserves the sets of vertices incident with the faces. Set $K=\lfloor3D/2\rfloor$ and $s=\lceil D/2\rceil$, with $D\ge5$ fixed as an upper bound. By the reduction of Jendrol' and Soták \cite[Theorems 3--4]{src7}, if some plane graph of maximum face size at most $D$ requires more than $K$ colours, so does a subdivision $G$ of a simple $3$-connected plane graph $R$. Their separating-cycle argument applies at fixed capacity $D$: each smaller piece has maximum face size at most $D$ and its copy of the cut cycle is facial. Its colours on the cut cycle can therefore be matched to those of the other piece by a permutation. Their elementary base case treats graphs with at most three faces. Among failing subdivisions at this capacity choose one with the fewest vertices. The faces of $R$ and $G$ correspond. Two faces of $R$ share at most one edge, and their intersection is empty, a vertex or the two ends and the edge between them.
\paragraph{A reduction on three faces.}
Suppose three faces $F_1,F_2,F_3$ are pairwise edge-adjacent in
$R$. Let $m_i$ count the internal subdivision vertices on the edge shared
by the other two faces, and put $M=m_1+m_2+m_3$.
If $\max_i m_i+\min_i m_i\ge s-2$, any cyclic $K$-colouring obtained
after suppressing all $M$ vertices extends to the original graph.

For an earlier use of Hall's theorem to extend partial colourings under related facial-distance constraints, see Havet, Král', Sereni and Škrekovski \cite{src19}. Here let $C_i$ be the palette on $F_i$ after suppression.
Thus $|C_i|\le D-M+m_i$ and $|C_i\cap C_j|\ge2$ whenever $i\ne j$,
since the two original endpoints of the common edge have distinct
colours. The vertices to restore form a clique. Each of the $m_i$
vertices can take any colour of
$A_i=[K]\setminus(C_j\cup C_k)$, where $\{i,j,k\}=\{1,2,3\}$.
Hall's theorem \cite{src18} requires only the three single types, their three pairs,
and the set of all types.
For a single type,
\[
 |A_i|\ge K-|C_j|-|C_k|+2\ge m_i+M+2-s\ge m_i.
\]
For a pair of types,
\[
 [K]\setminus(A_i\cup A_j)=C_k\cup(C_i\cap C_j).
\]
Here $|C_k|\le D-m_i-m_j$, while
\[
 |(C_i\cap C_j)\setminus C_k|
 \le \min(|C_i|,|C_j|)-2
 \le D-m_k-\max(m_i,m_j)-2\le D-s .
\]
Hence $|A_i\cup A_j|\ge m_i+m_j$. Finally, each colour unavailable on
all three types appears on at least two faces, and the total number of
coloured incidences is at most $3D-2M$. Consequently
$|A_1\cup A_2\cup A_3|\ge K-\lfloor(3D-2M)/2\rfloor=M$.
This verifies Hall's condition.

A single subdivided edge of multiplicity $m\ge s-2$ can likewise be
suppressed and restored: at most $2(D-m)-2$ colours occur on its two
faces after suppression, so at least $m$ remain.

It follows that for any three original faces the number of vertices on at least two of them is at most $D+1$. At most six original vertices qualify, by the three pairwise intersections. If all pairs of faces share a core edge, let $a\ge b\ge c$ be the subdivision counts on these edges. When $a>0$ minimality gives $a+c\le s-3$. The number of qualifying vertices is then at most $6+a+b+c\le6+2(s-3)=2s\le D+1$. When $a=0$ the bound is immediate. If some pair does not share a core edge, there are at most two contributing edges. The single-edge reduction bounds their subdivision counts by $s-3$ apiece. This gives the same conclusion.

The map-clique classification of Chen, Grigni and Papadimitriou \cite{src4} also gives the following interpretation. In the plane incidence drawing, a clique of size at least five either has all but at most one vertex on a single face, or has every vertex on at least two of three faces. Thus this minimum counterexample has cyclic clique number at most $D+1$. Only the bound for three specified faces is needed below.
\section{Encoding conflicts and arranging the colours}\label{a-large}
For a set of selected vertices of a plane graph, its conflict graph has the selected vertices as its vertex set, adjacent precisely when they share a face. The following construction applies to the whole graph or to any selection. Take the planar incidence graph between selected vertices and face points, keeping one edge per incidence. Orient it with outdegree at most two everywhere. This is the bounded-outdegree orientation criterion associated with Hakimi \cite{src20}; the short proof below uses Hall's theorem \cite{src18}. Indeed, matching each edge to one of two slots at one of its ends is possible by Hall's theorem: every simple planar bipartite subgraph has at most twice as many edges as vertices. Orient each edge from the endpoint whose slot it uses.

Represent each selected vertex by an edge of a loopless multigraph $M$, joining the face points of its outgoing incidences. If it has fewer than two, supply a distinct private endpoint for each missing endpoint. The graph $M$ is planar: retain the outgoing incidences at the selected vertices, suppress those of degree two, and insert the private endpoints locally. We have $\Delta(M)\le D$. With the vertices of the conflict graph identified with $E(M)$, incident edges of $M$ always conflict. Let $F$ consist of the remaining conflicts. Every edge of $F$ joins two nonincident edges of $M$.

\begin{notealemma}\label{a-sparse}
Every subset $X$ of $E(M)$ satisfies $|E(F[X])|\le5|X|$.
\end{notealemma}
\begin{proof}
Each face point $f$ has at most two outgoing incidences. When these exist, name their selected endpoints the first and, if present, second exception at $f$. Contract the incidence to the first exception at each such face point. No two selected vertices are identified. Delete the other face points and discard loops and duplicate edges. The resulting simple planar graph on the selected vertices contains all pairs formed by a first exception and another vertex of the same face.

For each conflict left over, choose a face witnessing it. Its endpoints could not both have directed their incidences towards that face, or the conflict would be in the line graph of $M$. Neither endpoint is the first exception. Thus one is the second exception and the other directed its incidence to the face. Orient the conflict from this other endpoint. There is at most one such outgoing conflict per outgoing incidence, hence at most two per selected vertex. On $X$ the planar graph contributes at most $3|X|$ edges and this orientation at most $2|X|$.
\end{proof}

Write $T$ for the maximum number of edges of $M$ spanned by three of its vertices (take zero if no such triple exists). For the minimum counterexample of Section~2, $T\le D+1$. If all three points are faces, each edge of $M$ between two of them represents a vertex incident with at least two of those faces. If a private endpoint occurs, the only possible edges are those between the other two points and at most one at the private endpoint, giving at most $D+1$.

Orient the underlying simple graph of $M$ with outdegree at most three. This time the slot argument uses the planar bound $|E|\le3|V|$. Orient each entire parallel class alike. Fix a positive integer $m$. Balancing edge classes locally has a precedent in de Werra's work on equitable edge partitions and scheduling \cite{src21}. The shift below must also control conflicts between different heads. At each head $u$, put its incoming edges in order with parallel classes consecutive, then deal these edges cyclically into $m$ numbered groups. We may cyclically shift the numbers independently at each head. Every group receives at most the ceiling of its share of the total entering $u$ and at most the ceiling of its share of any parallel class. For the degree at $u$, count its incoming total and its at most three outgoing classes. For the edges on a triple, count at most three classes. For every group $i$ the resulting multigraph $M_i$ therefore satisfies
\begin{equation}\label{a-loads}
 \Delta(M_i)\le \lceil D/m\rceil+3,\qquad
 |E(M_i[U])|\le\lceil T/m\rceil+2\quad (|U|=3).
\end{equation}
Here the sum of at most $b$ ceilings is at most the ceiling of the sum plus $b-1$.

To choose the shifts, form an auxiliary multigraph on the heads, with one edge for each conflict in $F$, joining the heads of the two corresponding edges of $M$. There are no loops. A set of heads $W$ receives at most $D|W|$ edges of $M$. Lemma~\ref{a-sparse} bounds the number of auxiliary edges internal to $W$ by $5D|W|$. Repeatedly remove a head of degree at most $10D$, then reverse the removal order. In this order each head has at most $10D$ auxiliary edges to earlier heads, counted with multiplicity.

When processing a head, each conflict with an earlier head gives equal group numbers for exactly one of the $m$ possible cyclic shifts. Choose a shift for which at most $10D/m$ such conflicts give equal numbers. For each of them set aside its endpoint at the current head. Let $Z\subseteq E(M)$ be the edges set aside. Every conflict of $F$ within one group meets $Z$, and at most $10D/m$ edges entering each head belong to $Z$. Each vertex sends edges to at most three other heads, so $\Delta(M[Z])\le40D/m$, where $M[Z]$ denotes the multigraph with edge set $Z$.

We use the Goldberg--Seymour theorem in the form proved by Chen, Jing and Zang \cite{src3}; Chen, Hao, Yu and Zang give a second proof \cite{src22}. A loopless multigraph $N$ has an edge colouring with at most
\[
 \max\left\{\Delta(N)+1,\;\max_{|U|\ge3\ \mathrm{odd}}
 \left\lceil\frac{2|E(N[U])|}{|U|-1}\right\rceil\right\}
\]
colours, where $U$ ranges over vertex sets of odd order at least three, with the second maximum omitted if empty. In a group after removing $Z$, a proper edge colouring respects every remaining intra-group conflict. Use disjoint palettes for the groups. To colour $Z$, the line graph of $M[Z]$ has maximum degree at most $80D/m$. Every nonempty subset of $Z$ has a vertex with at most ten neighbours from $F$ by Lemma~\ref{a-sparse}. Successive deletion and reverse greedy colouring use at most $80D/m+11$ fresh colours on $Z$.

\begin{proof}[Completion of the proof of Theorem~\ref{a-main}]
Use the minimum counterexample and take $m=\lceil D/29\rceil$. Equation~\eqref{a-loads} and $T\le D+1$ give degree at most $32$ and at most $32$ edges on a triple in each group. For odd $r=|U|\ge5$, the density is at most $32r/(r-1)\le40$. Thus each group uses at most $40$ colours. The palette on $Z$ has size at most $80\cdot29+11=2331$. In total,
\[
 \chi_c(G)\le40\lceil D/29\rceil+2331
 \le \frac{40D}{29}+2371\le\frac{3D}{2}
 \qquad(D\ge19{,}646).
\]
Since the chromatic number is integral this contradicts the definition of the counterexample.
\end{proof}

\paragraph{Dependence on the cyclic clique number.}
More generally, if $\omega$ is the largest number of pairwise cofacial selected vertices, then $T\le\omega$, since the edges on any triple are pairwise incident. In a group, triples therefore cost at most $\lceil\omega/m\rceil+2$ colours; odd sets of size at least five have density at most $(5/4)(D/m+4)$. The preceding construction, with $m=\lceil\sqrt D\rceil$, proves
\[
 \chi\le\max\{\omega,5D/4\}+O(\sqrt D)
\]
for the conflict graph on any set of selected vertices. The coefficient $5/4$ is necessary even when $\omega=D$. Start with a pentagonal prism, subdividing its five edges between the two bases so that each resulting path has $k\ge5$ vertices including its ends. The five paths, called columns here, are cliques; consecutive columns also form cliques. The maximum face size is $D=2k$. A colour occurs on at most two of the $5k$ vertices, so at least $\lceil5k/2\rceil$ colours are needed. A clique using interiors of two columns must use two consecutive columns and is confined to their union. A clique using only one column's interior sees at most $k-2$ interior vertices and six end vertices. A clique using no interior vertices has size at most ten. Hence the cyclic clique number is $2k$.

\paragraph{AI declaration and handover.}
The research prompts on 9 November 2026 sought a counterexample and then specified Borodin's $3/2$ conjecture. ChatGPT proposed this positive argument during that search and prepared the mathematical draft and its reference notes. The AI checked the inequalities internally and searched the literature. Those checks do not constitute independent human verification. The submission concerns the large-face result and its clique bound. A future team is invited to test the three-face Hall bound, audit the shift and deletion argument, and reassess priority and attribution before deciding whether to publish. 

\normalsize
\section*{Sources and proof ingredients}
\href{https://arxiv.org/abs/2009.10436}{Jendroľ and Soták} give the subdivision reduction. \href{https://doi.org/10.1007/s00493-013-2573-2}{Amini, Esperet and van den Heuvel} obtain the asymptotic cyclic list-colouring bound and use auxiliary edge-colouring problems. The proposed exact integer bound uses an additional three-face reduction and control of the remaining conflicts. The edge-colouring step invokes the \href{https://doi.org/10.1007/s10878-025-01348-6}{Goldberg--Seymour theorem}.
\par\medskip
\href{https://doi.org/10.1002/jgt.3190110407}{Plummer and Toft} are the source for polyhedra and the sharpness examples. \href{https://arxiv.org/abs/1603.06722}{Cyclic coloring of plane graphs with maximum face size 16 and 17} distinguishes the two conjectures. The small polyhedral examples address the strengthening attributed to Horňák and Zlámalová in Part~III. For those examples priority concerns the colouring property, not the underlying solids.
\endgroup

\begingroup

\projectpart{b}{Subdivisions and special cases}
\section*{Subdivisions and finite face censuses}
\setcounter{section}{0}\renewcommand{\thesection}{\Alph{section}}\renewcommand{\theHsection}{\arabic{part}.app.\arabic{section}}
\section{A bound in terms of the unsubdivided graph}\label{b-greedy}

\noindent\textbf{Theorem.}
Let $G$ be a subdivision of a simple $3$-connected plane graph $R$. Let
$D$ be the maximum face size of $G$, $c=\chi_c(R)$, and
$L$ the maximum number of subdivision vertices on one face. Put
$q=\lfloor3D/2\rfloor-c$. If
\[
 q\ge L+1
 \quad\hbox{and}\quad
 q\ge \frac54\left(D-\frac{c+2}{2}\right),
\]
then $\chi_c(G)\le\lfloor3D/2\rfloor$. In particular, the conclusion
holds whenever $D\ge 2c-4$.

\smallskip\noindent\textit{Proof.}
Start with a cyclic $c$-colouring of $R$. As in Jendrol' and Sot\'ak
\cite{src7}, represent each subdivision vertex by an edge joining its two
incident faces. While possible, colour one such edge with an original
colour absent at both ends. Here a colour is present at a face if an
original or already coloured subdivision vertex on that face has that
colour. Each assignment preserves cyclic properness.

Write $H$ for the multigraph of edges left uncoloured, and let $b_u$
be the number of colours present at face $u$. We have
$d_H(u)+b_u\le D$ and $\Delta(H)\le L$. For every edge $uv$ of $H$,
the two face palettes contain all $c$ original colours between them.
They have at least two common colours, those of the two endpoints of the
underlying edge of $R$. Consequently
\begin{equation}\label{b-eq:palette-sum}
 b_u+b_v\ge c+2.
\end{equation}

It suffices to colour the remaining edges with $q$ fresh colours.
Suppose this is impossible. As $q\ge\Delta(H)+1$, the
Goldberg--Seymour theorem \cite{src3} yields an odd set $U$ with
$2|E(H[U])|>q(|U|-1)$. Choose such a set of smallest size and write
$s=|U|$. We claim that $H[U]-v$ has a perfect matching for each $v\in U$.
Otherwise, by Tutte's theorem \cite{src28}, there is a set
$W\subseteq U\setminus\{v\}$ for which
$H[U]-(W\cup\{v\})$ has $o\ge |W|+2$ odd components. The difference
is at least two by parity. Each odd component $C$ spans at most
$q(|C|-1)/2$ edges by the minimality of $U$. An even component spans at
most $q|C|/2$ by the maximum-degree bound. Edges incident with
$W\cup\{v\}$ number at most $q(|W|+1)$. Adding these bounds gives
\[
 2|E(H[U])|\le q\bigl(s+|W|+1-o\bigr)\le q(s-1),
\]
a contradiction.

If $s=3$, the claim forces all three pairs of faces in $U$ to have
uncoloured edges. Each original colour therefore occurs on at least
two faces of $U$, since its absence on a pair would have allowed a
further greedy assignment. The three face sizes give
$2|E(H[U])|+2c\le3D$, whence $|E(H[U])|\le q$, a contradiction.

Thus $s\ge5$. For each $v\in U$, sum \eqref{b-eq:palette-sum} over a
perfect matching of $H[U]-v$. This gives
$\sum_{u\in U\setminus\{v\}}b_u\ge(s-1)(c+2)/2$.
Summing over $v$ yields $\sum_{u\in U}b_u\ge s(c+2)/2$. Therefore
\[
 \frac{2|E(H[U])|}{s-1}
 \le \frac{\sum_{u\in U}(D-b_u)}{s-1}
 \le \frac{s}{s-1}\left(D-\frac{c+2}{2}\right)
 \le \frac54\left(D-\frac{c+2}{2}\right)\le q.
\]
This contradiction proves the first assertion.

Finally $L\le D-3$ since every face of $R$ has at least three vertices.
If $D\ge2c-4$ then
$q=D+\lfloor D/2\rfloor-c\ge D-2\ge L+1$.
For even $D$ the other required difference is
\[
 q-\frac54\left(D-\frac{c+2}{2}\right)
 =\frac D4-\frac{3c}{8}+\frac54
 \ge\frac c8+\frac14.
\]
For odd $D$, the difference decreases by $1/2$ at the same value of
$D$, and $D\ge2c-3$ gives a lower bound of $c/8$.
\hfill$\square$

\section{The ten-colour extension at face size seven}
\begin{notebtheorem}\label{b-pent}
Let $R$ be a finite simple $3$-connected plane graph of maximum face size at most five. If a subdivision $G$ of $R$ has maximum face size at most seven, then $G$ admits a cyclic colouring with ten colours.
\end{notebtheorem}
We use the Four Colour Theorem \cite{src26} and the eight-colour theorem of Borodin, Sanders and Zhao for plane graphs of maximum face size at most five \cite{src2}. We work on the sphere. A face of a simple $3$-connected plane graph is bounded by a cycle, and the boundaries of two distinct faces meet in at most one vertex or in exactly one edge with its ends.

\subsection*{Reduction to disjoint odd cycles}

Suppose a subdivision of $R$ contradicts Theorem~\ref{b-pent}. Among the subdivisions obtainable from it by smoothing degree-two vertices that still contradict the theorem, take one with as few subdivision vertices as possible. Smoothing a subdivision vertex preserves all cofacial pairs of vertices other than the one removed, and face sizes cannot increase. Every subdivision vertex therefore has at least ten cyclic neighbours, since otherwise one can extend a colouring of the smoothed graph greedily. If one original edge has $t\ge1$ subdivision vertices, the two faces $f,g$ at that edge share exactly $t+2$ vertices. A subdivision vertex on that edge has precisely
\[
 |f|+|g|-t-3\le 11-t
\]
cyclic neighbours. Thus $t=1$, $|f|=|g|=7$, and each subdivision vertex has precisely ten cyclic neighbours.

In the dual $R^*$ take the subgraph $S$ consisting of the edges dual to the subdivided edges of $R$, omitting isolated vertices. It is simple, and every vertex of $S$ has degree at least two, since its corresponding face had size at most five in $R$ and has size seven now. Conflicts between subdivision vertices are exactly incidences between edges of $S$.

We show that the components of $S$ are odd cycles. If $S$ contains an even cycle, smooth the subdivision vertices belonging to its edges and ten-colour the remainder by minimality. Each smoothed vertex has at most eight coloured neighbours, leaving a list of at least two colours. The induced conflicts form an even cycle, which is colourable from lists of size two: shrink the lists to size two, alternate if all are equal, and otherwise colour one endpoint of an edge of unequal lists with a colour missing from the other endpoint, proceeding around the cycle toward that other endpoint.

If an odd cycle of $S$ has an incident edge outside it with exactly one end on the cycle, smooth the vertices of this cycle and the extra edge. Their induced conflict graph $H$ is an odd cycle with an additional vertex joined to two consecutive cycle vertices. Each list left by a colouring of the remainder is at least the corresponding degree in $H$. Such lists colour $H$. Indeed, if some list exceeds the degree, greedily colour the vertices toward this vertex along a spanning tree, leaving it last. Otherwise choose one neighbour $u$ of the additional vertex $w$. Its list has size three and that of $w$ has size two. Colour $u$ with a colour absent from the list at $w$. The graph $H-u$ is connected and now $w$ has more available colours than its degree in $H-u$, so the same greedy argument finishes. An odd cycle with a chord yields an even cycle on one side of the chord. Consequently a component with a cycle consists precisely of that odd cycle. The minimum degree two excludes all other components.

Each dual face-centre on an active cycle had degree five as a face of $R$, because exactly two incident edges were subdivided. We henceforth use $f_i$ to mean these \emph{original pentagons}. Consecutive pentagons $f_i,f_{i+1}$ share the original crossing edge and their union has eight distinct old vertices.

\subsection*{Geometry and lists at a cycle}

Draw each component $C$ of $S$ as its natural dual Jordan curve through its face-centres, crossing each corresponding original edge once. These curves are pairwise disjoint. The components of their complement are called regions; their adjacency graph, with one edge per curve, is a tree. Every face of $R$ not traversed by a curve has all its vertices in a single region. Each traversed face has its vertices in the two adjacent regions, lying on the two boundary segments cut off by the curve. This follows from drawing each dual edge from face-centre to face-centre through the interior of its primal edge. A region colours its own original vertices.

Fix a cyclic colouring of $R$ using at most eight colours, called the original labels in $[8]$. A region may assign two shades to each of two distinct original labels and one shade to each of the six others. Thus the ten shades are partitioned into eight labelled sets. Choosing shades for vertices refines the original colouring. We allow different such partitions in different regions, but ensure at every curve there is a \emph{common projection}: a map from the ten shades into $[8]$ sending every shade actually used on the faces of the curve to its original label. This makes the colouring of the old vertices cyclic. A face contained in a single region is immediate, and a face meeting two regions cannot repeat a shade because its old labels are all distinct.

Label the cyclically ordered face-centres on a curve $C$ of odd length $m$ by $f_i$ ($i$ modulo $m$). The vertex inserted at its $i$th crossed edge has as list all shades absent from $f_i\cup f_{i+1}$, so every list has at least two elements. These $m$ vertices have just the conflicts of the $m$-cycle, and different components do not conflict. An odd cycle is colourable from lists of size at least two unless all lists equal the very same two-element set: if some list has size at least three, colour toward its vertex and leave it last; otherwise use the unequal-list argument above. We call the failure case a \emph{bad cycle}. In a bad cycle all consecutive face unions exhibit the same eight shades, and every union uses eight distinct shades on its eight distinct vertices.

\begin{noteblemma}\label{b-project}
In the presence of a common projection at $C$, badness implies that every consecutive face union uses all eight original labels once, and no two shades of the same original label occur anywhere on the curve's faces.
\end{noteblemma}
\begin{proof}
If two shades of the same old label occur at all, they both occur in \emph{every} consecutive face union, since all such unions have identical shade sets. Each pentagon uses that label at most once. Hence the two shades must alternate from face to face around an odd cycle, a contradiction. All eight shades in the fixed union therefore project to different labels.
\end{proof}

Call a curve \emph{initially bad} if every consecutive face union has all eight original labels. By Lemma~\ref{b-project}, other curves cannot become bad under the common-projection rule. Also, a triangle of $S$ cannot be initially bad: the complements of the original colour sets on its three pentagons would be pairwise disjoint three-element subsets of $[8]$. Hence we need only repair initially bad curves of length at least five.

\begin{noteblemma}\label{b-side}
Consider one side of a dual curve of length $m\ge5$. Either that side contains exactly one original vertex, or there is an original vertex on the boundary segments on that side which appears in some but not all of the $m$ consecutive face unions.
\end{noteblemma}
\begin{proof}
Let $U$ be the set of original vertices on the boundary segments on this side. Write $a_i$ for the number on the segment of face $f_i$ (allowing $a_i=1$). Each consecutive pair of these segments has exactly one vertex in common, namely the endpoint on this side of the crossed edge. If every vertex of $U$ appears in every consecutive union, then $a_i+a_{i+1}-1=|U|$ for all $i$. Since $m$ is odd, $a_i=a$ for all $i$ and $|U|=2a-1$.

The concatenated segments form the outer boundary walk of the connected graph of original vertices and edges on that side, taking the opposite side as exterior. Indeed the crossed edges form a bond, as follows by plane cut--cycle duality; deleting them merges the consecutive pentagons into the single annular gap between the two connected sides, and following one boundary of the gap traces exactly the stated concatenation. Thus its length is $m(a-1)$. Any outer boundary walk with $b$ distinct vertices has length at most $2(b-1)$. For instance, the edges on this walk form a connected plane graph whose blocks are bridges or cycles: a nontrivial block has the outer boundary cycle of that block, with no internal edge qualifying as a boundary edge. A bridge contributes two to the walk, and a cycle on $r$ vertices contributes $r\le2(r-1)$; summing over blocks uses $\sum_B(|V(B)|-1)=b-1$. Consequently
\[
 m(a-1)\le2(|U|-1)=4(a-1).
\]
This implies $a=1$, since $m\ge5$. The side graph then has outer boundary walk of length zero. A connected plane graph containing an edge has a nonempty outer boundary walk, so this side consists of its single vertex.
\end{proof}

A curve with a singleton side of centre $v$ is called a hub curve. Such a side contains no further curves, since there are no edges entirely on that side. The crossing edges are all the edges of $R$ incident with $v$, and all its curve faces are incident with $v$.

\begin{noteblemma}\label{b-hub}
In an initially bad hub curve there are at least seven crossing edges. For each old label other than that of the centre, at least three distinct vertices with that label occur on the peripheral side among the curve faces.
\end{noteblemma}
\begin{proof}
For one of the seven labels $c$ other than the centre label, let $n_c$ count faces among the $m$ pentagons containing $c$. Every adjacent pair has $c$ in its union. There are therefore $2n_c-m$ adjacent pairs that contain $c$ in both faces. This nonnegative number is odd, hence positive. In each such pair badness of the original labels means it is the same occurrence, at the peripheral endpoint of their common crossed edge. Each of the seven labels therefore occurs at some peripheral spoke endpoint, giving $m\ge7$. A peripheral vertex lies on at most two of these faces, and if it lies on two they are consecutive. Indeed two faces containing both it and the centre must share the edge joining them, and this is one of the crossed edges. Thus any one peripheral vertex accounts for at most three of the $m$ adjacent pairs. The at least seven required occurrences across the pairs come from at least three distinct peripheral vertices.
\end{proof}

\subsection*{Choosing the refinements}

If there are no curves, use the original colouring. Otherwise remove from the region tree the leaves given by singleton sides of hub curves. At least one region remains: two singleton sides of the same curve would permit at most one crossing edge since $R$ is simple. Root the remaining tree arbitrarily. From each remaining region $P$ we arrange the colouring constraints at its parent curve and all the hub curves whose peripheral side is in $P$, leaving the constraints at its nonhub child curves for later. A hub centre will use any shade compatible with the partition of its peripheral region; it belongs to no other curve. The region immediately adjacent to a side of a curve contains all the vertices on that side's boundary segments, even if other curves are nested farther in that side.

Choose any two original labels to split at the root, and any corresponding partition of the ten shades. At a nonroot region $P$, inspect the already chosen parent-side shades on the parent curve $C$.
\begin{enumerate}
\item If two shades for one original label already occur on the parent side, retain the parent's partition in $P$. Lemma~\ref{b-project} ensures that $C$ is good regardless of the choices in $P$.
\item Otherwise the parent vertices of $C$ use at most one shade per original label, and these shades give an injective partial assignment of original labels to shades. Extend it to an injection of all eight labels into the ten shades. The remaining two shades can be used as second shades for \emph{any} two different original labels in $P$. With any such choice, the partition in $P$ itself supplies a common projection at $C$, including all previously assigned parent-side shades. If $C$ is not initially bad, choose the two labels arbitrarily.

If $C$ is initially bad, it has length at least five, and its child side is nonsingleton by construction. By Lemma~\ref{b-side} there is a vertex $w$ on this side present in some but not all adjacent face unions. Choose its old label $c$ as one of the two split labels in $P$. If that label has an occurrence on the parent side of $C$, prescribe the shade of $w$ to be the second shade for $c$, different from that parent occurrence. Otherwise an adjacent union missing $w$ has a different occurrence $w'$ of $c$ on the child side. Prescribe that $w,w'$ use different shades. Choose the other split label arbitrarily, distinct from $c$. Either prescription produces two shades of the same label on the faces of $C$, precluding badness. There is just one such prescription in $P$, because it has just one parent.
\end{enumerate}

We verify that these prescriptions and the hub constraints can be met simultaneously. Assign each initially bad hub curve bordering $P$ to one of $P$'s two split labels different from its centre's label. For an assigned label $c$, each of its assigned hub curves has at least three distinct peripheral witnesses in $P$ by Lemma~\ref{b-hub}. Choose three of them and require that they are not monochromatic in their two shades. The same $c$ may have one additional prescription from the parent curve: a prescribed shade for one vertex, or an inequality between two vertices.

There is a planar graph on the $c$-vertices of $P$ containing a triangle for each chosen triple and the edge for the single extra inequality if needed. To see this, overlay the selected dual curves with radial edges from their face-centres to the corresponding witnesses. In the drawing within a polygonal face, radial edges to its corners can be placed between the dual rays through crossed edge midpoints in the proper circular order. Edges of this incidence drawing only meet at their ends. Contract each hub curve to its own node (contract a spanning path of the cycle and discard the remaining loop) and retain a three-leaf star to its chosen witnesses. For the inequality, contract the parent curve similarly and retain its two-leaf star to its two witnesses. All contracted curves are disjoint. Replace each three-leaf star by a triangle along the three arms in a small neighbourhood of the star, and suppress the two-leaf centre to obtain its edge. These graph operations preserve planarity and the witnesses within each triple or pair are distinct.

Four-colour this graph, then partition the four colours into two pairs, one for each shade of $c$. Every triangle receives both shades. If the extra inequality edge exists, partition the colours so its ends are in opposite pairs. If the single prescribed shade is needed instead, interchange the two pairs if necessary. The two split labels can be treated independently; their sets of available shades in $P$ are disjoint. Nonsplit labels have a unique shade. Every assigned initially bad hub curve now displays both shades of its assigned old label and hence is good, using the common partition for $P$ and its hub centres. Noninitially bad hub curves are good by Lemma~\ref{b-project} regardless of these choices.

Proceed from root toward the leaves. Refinements in later regions change no vertices already coloured, and vertices on a curve occur only in its two adjoining regions. This gives a cyclic colouring of the core with all subdivision cycles list-colourable. Extending independently around those cycles gives a ten-colouring of $G$, the required contradiction.

\section{The remaining cases for small core faces}

Every subdivision of a simple $3$-connected plane graph with core faces of size at most five satisfies Borodin's conjectured bound when its maximum face size $D$ is at least six. The case $D=6$ is known, the region argument above treats $D=7$, and the greedy theorem applies for $D\ge12$ since the core admits eight colours. We give the remaining arguments. In this section $D$ is an upper capacity for the face sizes, $k=\lfloor3D/2\rfloor$, and subdivisions are always taken over the same fixed core $R$. When choosing a minimum counterexample we may smooth any number of subdivision vertices before appealing to minimality.

\paragraph{Even $D$.} Start from a cyclic colouring of $R$ with colours taken from the full cyclic palette. For an edge of the subdivision multigraph $S$ let $p\le r\le5$ be the sizes of the two original incident faces. Its list contains at least $k-(p+r-2)$ colours because the two faces share the endpoints of their common edge. The two degrees in $S$ are at most $D-p,D-r$ respectively. The local list-edge theorem of Borodin, Kostochka and Woodall states that lists of size at least
\[
 \max(d(u),d(v))+\lfloor\min(d(u),d(v))/2\rfloor
\]
suffice for a list-edge colouring of a multigraph \cite{src23}. This threshold is monotone in both degrees. The difference between our list lower bound and $(D-p)+\lfloor(D-r)/2\rfloor$ is
\[
 \lfloor D/2\rfloor+2-r-\lfloor(D-r)/2\rfloor.
\]
For even $D$ and $r\in\{3,4,5\}$ it is nonnegative (and for $r\le4$ it is nonnegative regardless of parity). Thus we can extend the core colouring.

\paragraph{Odd $D=9,11$.}
As in the greedy theorem, we use all eight old palette names whether or not the initial colouring uses them all. Greedily use these old colours on subdivision edges when available at both ends. Write $H$ for the remaining subdivision multigraph, $b_u$ for the number of colours present at the face $u$, and $q=k-8$. At maximality each residual edge satisfies $b_u+b_v\ge10$ and hence $d_H(u)+d_H(v)\le2D-10$. We will restore maximality whenever we change the partial colouring. In the cases at hand
\[
 (D,q,t)=(9,5,2)\quad\text{or}\quad(11,8,3),
\]
where $t=\lceil D/2\rceil-3$ bounds the multiplicity in the full subdivision multigraph by the smoothing reduction.

First ensure that $\Delta(H)\le q$. This is immediate at $D=11$, since the subdivision load on any face is at most $11-3=8$. Suppose $D=9$. A residual vertex $x$ of degree six is a triangular core face, each of whose three original edges carries two subdivision vertices, all uncoloured. Thus its three neighbours in $S$ are distinct. No simple path of three doubly subdivided sides is possible in the dual support of a minimum counterexample. Indeed every subdivision vertex on such a side has cyclic degree exactly $k$, by the smoothing calculation. Choose one subdivision vertex from each of the first and third sides of a three-edge path, and both from its middle side. These four vertices induce a diamond in the cyclic conflict graph. Smoothing them leaves lists of size at least their respective degrees in the diamond, by minimality and cyclic degree $k$. Such lists colour a diamond. If a list exceeds its degree, colour greedily toward that vertex along a spanning tree and leave it last. Otherwise colour a vertex of degree three with a colour absent from the list at a degree-two neighbour, then apply the same greedy argument in the remaining connected graph. This proves the claimed prohibition.

Choose a neighbour $y$ of $x$. The bound on $b_x+b_y$ gives $b_y\ge7$ since $b_x=3$. Both $xy$ edges remain, so $b_y=7$ and $d_H(y)=2$. The two shared endpoints supply exactly the two colours from the triangle palette at $x$ that also occur at $y$, because the two palettes have sizes three and seven and their union has size eight. The remaining five colours at $y$ are precisely the five old colours absent at $x$. Since the original face size at $y$ is at most five, some already greedily coloured subdivision edge $yz$ carries one of these five colours, say $a$. (Every coloured subdivision edge at $y$ uses a colour outside the two original common endpoints.) Uncolour $yz$ and colour one of the two blank copies of $xy$ with $a$. This gains a residual degree at $z$ and loses one at $x$. The new degree at $z$ cannot be six: otherwise $z$ is also a triangular core face with three doubly subdivided sides, in particular $yz$ is doubled. Since $x$ has three distinct doubled neighbours there exists $w\notin\{y,z\}$ with $wx$ doubled; then $w,x,y,z$ is a forbidden doubly subdivided path. Here $z\ne x$ since both copies of $xy$ were blank. Return to a maximal greedy partial colouring by using any available old colour on residual edges. This cannot increase any residual degree. The number of degree-six residual vertices drops, so repetition gives $\Delta(H)\le5$.

In either case it remains to show that $H$ is $q$-edge-colourable. Otherwise choose an edge-minimal subgraph $J$ that is not, so $\chi'(J)=q+1$. If $J$ has a vertex $x$ of degree $q$, every neighbour $y$ satisfies
\[
 d_J(y)+\mu_J(x,y)\le 2D-10-q+t\le q
\]
(the right side before the last inequality is $5$ or $7$, respectively). This contradicts the multigraph fan equation of Vizing. Explicitly, a maximal multifan around $x$, beginning at an uncoloured critical edge in a $q$-colouring of its deletion, has a nonempty set $Y$ of neighbours with
\[
 \sum_{y\in Y}\bigl(d_J(y)+\mu_J(x,y)\bigr)\ge q|Y|+2.
\]
See the multigraph fan equation in \cite{src25,src27}.

It follows that $\Delta(J)\le q-1$. Apply the odd-set part of the greedy-palette proof to $J$, which satisfies the same palette inequalities as $H$ (use the $b_u$ from $H$). The Goldberg--Seymour theorem produces a minimal odd witness if $J$ is not $q$-edge-colourable. The preceding matching argument excludes witnesses of size three and bounds the density of larger witnesses by $(5/4)(D-5)$, which is at most $q$ for $D=9,11$. This contradiction completes the proof.

In particular, every proper subdivision of a simple $3$-connected pentangulation satisfies Borodin's bound. Indeed any subdivision vertex raises the maximum face size above five. The unsubdivided case $D=5$ remains open in this family. Jendrol' and Soták previously established the even-$D$ conclusion for subdivisions of pentangulations \cite[Corollary~2]{src7}.

\section{Graphs with few faces}
\begin{notebtheorem}
Every plane graph with at most nine faces and maximum face size $D\ge3$ satisfies Borodin's bound.
\end{notebtheorem}
\begin{proof}
Use the Jendrol'--Soták reduction at fixed face capacity $D$ as in Section~2. Splitting at a separating cycle produces pieces with fewer faces; subdivisions preserve the number of faces. Thus it suffices to check subdivisions of simple polyhedral cores with four through nine faces. The following numbers were obtained by enumerating all cores and colouring their conflict graphs exactly.
\begin{center}
\begin{tabular}{r r r}
\toprule Faces of core & Distinct cores & Largest $\chi_c$ of a core\\\midrule
4&1&4\\ 5&2&6\\ 6&7&6\\ 7&34&7\\ 8&257&8\\ 9&2,606&9\\\bottomrule
\end{tabular}
\end{center}
The large-face theorem in the main manuscript is not needed here. By Section~\ref{b-greedy} the cases $D\ge2\chi_c(R)-4$ follow for each core. In a minimum counterexample each multiplicity is at most $\max(0,\lceil D/2\rceil-3)$ by the single-edge reduction. On every face, the sum of the incident multiplicities is at most $D$ minus its original size. Every integral vector satisfying these constraints is dominated by a coordinatewise maximal feasible vector. Increasing multiplicities preserves the conflicts on all previous vertices. Colourability of the maximal vector therefore suffices for each dominated vector, always with the budget $\lfloor3D/2\rfloor$ for the chosen capacity.

The accompanying verifier checked all eligible cores on four through eight faces at $3\le D\le11$, testing $60{,}533{,}306$ indexed maximal vectors. For nine-face cores it checked all remaining cases through $D=13$, testing $118{,}140{,}644$ vectors. Above these ranges Section~\ref{b-greedy} applies. No vector violated the bound.
\end{proof}

For reproducibility, the catalogue is constructed in the dual. The generator traverses all simple plane triangulations of a given order by diagonal flips, using Wagner's connectivity theorem \cite{src24}, and then deletes edges as long as $3$-connectivity is preserved. Every polyhedral graph can be triangulated on its own vertex set, and the intermediate graphs when those added edges are removed are still $3$-connected. The generator identifies duplicates by canonical rotation encodings, testing both orientations. For each feasible vector the colouring program uses sets of incident dual vertices to determine conflicts, iteratively deletes vertices of degree below the colour budget, and performs a complete search on the remainder. It treats two already used colours as interchangeable at a search node only when they forbid the same set of remaining vertices. The source, catalogues and numerical summaries are in the census archive.
\endgroup

\begingroup
\newcommand{\tightheading}[1]{\par\medskip\noindent{\bfseries #1}\enspace}
\projectpart{c}{Small polyhedral examples}
\noindent
Plummer and Toft conjectured that every $3$-connected plane graph $G$ of maximum face size $D$ has a cyclic colouring with $D+2$ colours \cite{src8}. In such a colouring, the vertices on each face must have distinct colours. Hor\v{n}ák and Zlámalová proposed the stronger bound $D+1$ for $D\ne4$ \cite{src29}, recorded as Conjecture~2.20 in \cite{src11}. The authors of the maximum-face-size 16 and 17 paper wrote that they knew no example attaining $D+2$ for $D>4$ \cite{src5}.
\tightheading{Theorem.} There exist $3$-connected plane graphs $G_5$ and $G_6$ with
\[
 (|V(G_5)|,D,\chi_c(G_5))=(13,5,7),\qquad
 (|V(G_6)|,D,\chi_c(G_6))=(15,6,8).
\]
Both examples refute the proposed strengthening for $D\ne4$. The original $D+2$ conjecture remains unresolved here.

\section{A square antiprism with a pyramid on top}
Let $H$ be the gyroelongated square pyramid (Johnson solid $J_{10}$~\cite{src30}). Glue a square pyramid to a square face of a square antiprism. Let $a_0,\ldots,a_3$ be the upper ring, $b_0,\ldots,b_3$ the lower ring, and $p$ the apex. Indices are modulo four. The outer square is $Q$, and the other faces are
\[
 P_i=p a_i a_{i+1},\qquad U_i=a_i a_{i+1}b_i,\qquad L_i=a_i b_{i-1} b_i .
\]
\begin{center}
\begin{tikzpicture}[line width=.8pt,draw=ink,scale=1.13]
\foreach \i in {0,...,3}{
 \coordinate (a\i) at ({90*\i}:1.00);
 \coordinate (b\i) at ({45+90*\i}:2.10);
}
\coordinate (p) at (0,0);
\foreach \i [evaluate=\i as \j using {int(mod(\i+1,4))}] in {0,...,3}{
 \fill[tint] (p)--(a\i)--(a\j)--cycle;
 \draw (a\i)--(b\i)--(a\j) (b\i)--(b\j);
}
\foreach \i [evaluate=\i as \j using {int(mod(\i+1,4))}] in {0,...,3}{
 \draw (p)--(a\i)--(a\j);
 \fill[teal] (b\i) circle(2pt) node[anchor={225+90*\i},inner sep=3pt] {$b_{\i}$};
 \fill[teal] (a\i) circle(2pt) node[anchor={180+90*\i},inner sep=3pt] {$a_{\i}$};
}
\fill[teal] (p) circle(2pt) node[anchor=south west,inner sep=2pt] {$p$};
\end{tikzpicture}
\end{center}
Let $G_5=H^*$. The dual of a convex polyhedron is polyhedral, and $H$ has maximum vertex degree five. A cyclic colour class of $G_5$ is a set of pairwise vertex-disjoint faces of $H$.
\par Three such faces would have to be triangles partitioning the nine vertices of $H$. One would contain $p$, say $P_0$. All four lower-ring vertices must occur in the other two triangles, so both are of type $L$. The available upper-ring vertices are $a_2,a_3$, yet $L_2$ and $L_3$ share $b_2$. Thus each colour covers at most two of the thirteen faces, giving $\chi_c(G_5)\ge7$. A seven-colouring pairs $P_i$ with $L_{i+2}$ for each $i$, pairs $U_0$ with $U_2$ and $U_1$ with $U_3$, and gives $Q$ its own colour.

\section{Five hexagons on fifteen vertices}
Draw hexagonal cycles $t_0\ldots t_5$ and $b_0\ldots b_5$ as the two boundary components of an annulus. Add three vertices $m_i$, $0\le i<3$. Join $m_i$ to each of $t_{2i},t_{2i+1},b_{2i},b_{2i+1}$. The two hexagonal caps, six triangles at the $m_i$, and three side hexagons account for all the faces. The side boundaries are
\[
 H_i=(m_i,t_{2i+1},t_{2i+2},m_{i+1},b_{2i+2},b_{2i+1}).
\]
Here the $t,b$ indices are taken modulo six and the $m$ indices modulo three.
\begin{center}
\begin{tikzpicture}[line width=.85pt,draw=ink,scale=1.25]
\foreach \i in {0,...,5}{
 \coordinate (T\i) at ({60*\i}:2.25);
 \coordinate (B\i) at ({60*\i}:.95);
}
\foreach \i in {0,...,2}{\coordinate (M\i) at ({120*\i+30}:1.40);}
\foreach \i [evaluate=\i as \j using {int(mod(\i+1,6))}] in {0,...,5}{
 \draw (T\i)--(T\j) (B\i)--(B\j);}
\foreach \i [evaluate=\i as \j using {int(2*\i)},evaluate=\i as \k using {int(2*\i+1)}] in {0,...,2}{
 \fill[tint] (M\i)--(T\j)--(T\k)--cycle;
 \fill[tint] (M\i)--(B\j)--(B\k)--cycle;
 \draw (T\j)--(T\k)--(M\i)--(T\j) (B\j)--(B\k)--(M\i)--(B\j);
 \fill[teal] (M\i) circle(2pt) node[anchor={120*\i-60},inner sep=3pt] {$m_{\i}$};
}
\foreach \i in {0,...,5}{
 \fill[teal] (T\i) circle(2pt) node[anchor={180+60*\i},inner sep=2.5pt] {$t_{\i}$};
 \fill[teal] (B\i) circle(2pt) node[anchor={60*\i},inner sep=2.5pt] {$b_{\i}$};
}
\end{tikzpicture}
\end{center}
The graph is $3$-connected. After deleting at most two vertices, if either cap loses two vertices, the opposite cap and all three $m_i$ survive, and every surviving vertex of the damaged cap reaches the opposite cap through its $m_i$. Otherwise each cap remains connected. At least one $m_i$ survives and reaches both caps: a cap would have to lose two vertices to destroy both neighbours of a surviving $m_i$. Every other surviving $m_i$ also reaches a cap.

Every vertex lies on exactly two of the five hexagons. Vertices sharing a colour must therefore occupy disjoint pairs of hexagons, so each colour occurs on at most two vertices. It follows that $\chi_c(G_6)\ge\lceil15/2\rceil=8$. The following eight classes give a cyclic colouring:
\[
 \begin{gathered}
 \{b_0,m_1\},\quad\{b_1,m_2\},\quad\{b_2,t_0\},\quad\{b_3,t_1\},\\
 \{b_4,t_2\},\quad\{b_5,t_3\},\quad\{m_0,t_4\},\quad\{t_5\}.
 \end{gathered}
\]
This gives examples of every order at least fifteen for $D=6$. Insert a new vertex in a triangular face and join it to the three corners. Their pairwise constraints survive, and the new vertex can take any colour missing from the triangle. The operation preserves $3$-connectivity, maximum face size and the cyclic chromatic number. It also leaves triangular faces for the next insertion.

\section{A bound on face packings at maximum degree five}
The two examples above use the fact that a colour covers at most two vertices. Can the same count force eight colours when $D=5$? It would require at least fifteen vertices.

\tightheading{Proposition.} If $H$ is a polyhedral graph of maximum degree at most five and no three of its faces are pairwise vertex-disjoint, then $H$ has at most fourteen faces.

\smallskip\noindent
Let $C$ be the intersection graph of the faces of $H$, where two faces are adjacent if they share a vertex. The planar incidence graph of vertices and faces of $H$ is a map-graph witness for $C$. By the clique classification of Chen, Grigni and Papadimitriou \cite{src4}, a clique of size at least five either has all but at most one of its faces incident with one vertex, or has three distinguished vertices such that every face in the clique contains at least two of them. The first case gives at most six faces. In the second case, each pair of distinguished vertices lies on at most two faces of a polyhedral graph. Summing over the three pairs gives at most six faces again.

Write $N=|V(C)|$, $v=|V(H)|$, $m=|E(H)|$, and $n_j=|\{x:d_H(x)=j\}|$. As $\alpha(C)\le2$, the vertices outside any closed neighbourhood form a clique, so $\delta(C)\ge N-7$. Two distinct faces of a polyhedral graph intersect in an edge, a vertex, or the empty set. Thus summing $\binom{d_H(x)}2$ over all vertices counts the edges of $C$ once, with a second count for the two faces incident with each edge of $H$. Since $m=v+N-2$ and $2\binom d2=7d-15-\mathbf{1}_{\{d=4\}}$ for $d\in\{3,4,5\}$,
\[
 e(C)=6(N-2)-\tfrac32 v-\tfrac12 n_4 \le 5(N-2).
\]
The inequality follows from $2m\le5v$, which gives $v\ge 2(N-2)/3$. Consequently $N(N-7)\le10(N-2)$, or $N(N-17)+20\le0$. The left-hand side is positive at $N=16$ and strictly increasing thereafter, so $N\le15$.

Suppose $N=15$. Now $\delta(C)\ge8$, $e(C)\ge60$, and $12\ge v\ge10$ by the displayed edge count and the planar bound $N\le2v-4$. Put $E=2e(C)-120$, the total excess of the degrees in $C$ over eight. For any face $f$ of $H$,
\[
 d_C(f)=\sum_{x\in f}(d_H(x)-2).
\]
Indeed each boundary edge accounts for one extra count of a neighbouring face in $\sum_{x\in f}(d_H(x)-1)$. If $f$ contains $a\ge3$ vertices of degree five, then $d_C(f)-8\ge3a-8\ge a-2$. Summing the resulting bound $a\le2+(d_C(f)-8)$ over all faces gives
\[
 5n_5\le 30+E.
\]

For $v=12$, the edge count and $e(C)\ge60$ give $n_4=0$, $E=0$. The degree sum of $H$ is $50$, so $n_5=7$, contradicting $5n_5\le30$.

For $v=11$, the degree sum is $48$. Thus $n_5=(15-n_4)/2$ and $E=3-n_4$, forcing $n_4=1$ or $3$. The first choice gives $5n_5=35>32$. The second gives $E=0$ and $n_5=6$. Every face has cyclic degree eight and contains exactly two degree-five vertices. Its remaining contribution to that degree is two, accounted for by one degree-four vertex or two degree-three vertices. There are only two degree-three vertices, so every face incident with either contains both. This would place the same pair on three faces.

For $v=10$, the degree sum is $46$, giving $n_5=6+n_3$, $n_4=4-2n_3$ and $E=2+2n_3$. The inequality $5n_5\le30+E$ forces $n_3=0$. Hence there are four vertices of degree four and six of degree five. The sum of the face sizes is $46$, so $H$ has fourteen triangles and one quadrangle. Every triangle has at most one degree-four vertex since its cyclic degree is at least eight. Every edge belongs to at least one triangle. It follows that the four degree-four vertices are independent, so exactly $23-4\cdot4=7$ edges join two degree-five vertices. The fourteen triangles each use at least one of these edges, accounting for all fourteen edge incidences. Thus every triangle has exactly two degree-five vertices. Take a degree-five vertex outside the quadrangle. Around it, the degrees of its neighbours alternate between four and five, which is impossible in a cycle of length five. This proves the proposition.\hfill$\square$

\tightheading{Corollary.} In a polyhedral graph $G$ of maximum face size at most five, every set of fifteen vertices contains three that are pairwise noncofacial.

\smallskip\noindent
Realize $G$ as the graph of a convex three-dimensional polytope $P$ by Steinitz's theorem, and take the convex hull $Q$ of a set $S$ of fifteen vertices. All points of $S$ are vertices of $Q$. If $Q$ is a polygon, its plane cannot contain a facet of $P$, since such a facet contains at most five vertices. A supporting plane of any facet of $P$ therefore meets $Q$ in at most a side, so cofacial pairs in $S$ are consecutive on the polygon and the conclusion follows.

Otherwise $Q$ is a three-dimensional polytope. For each facet $F$ of $P$, its supporting plane intersects $Q$ in $\operatorname{conv}(F\cap S)$ when $F\cap S$ is nonempty. Keep every facet of $Q$ supported by a facet plane of $P$ and triangulate all remaining facets. This adds edges to the polyhedral graph of $Q$, preserving simplicity and $3$-connectivity. Every retained facet has size at most five. Every pair in $S$ cofacial in $P$ still lies together on a retained facet or on an edge. The resulting graph on $S$ thus preserves all the original cofacial pairs. Applying the proposition to its dual proves the corollary.\hfill$\square$

\section{When facial conflicts form a line graph}

The five hexagons of $G_6$ explain all its cyclic adjacencies. Every triangle edge already belongs to a hexagon. This permits an exact description of the limitation of the construction.

Suppose a family of faces of a polyhedral graph accounts for all cyclic
adjacencies, and each vertex belongs to exactly two faces of the family.
Form a multigraph $M$ on the selected faces by making each original vertex
an edge between its two faces. The cyclic conflict graph is $L(M)$, so its
chromatic number is $\chi'(M)$. The incidence drawing gives a planar
embedding of $M$ by suppressing the original vertices. Distinct faces of a
polyhedral graph share at most two vertices, hence $M$ has maximum
multiplicity at most two. Also $\Delta(M)\le D$.

\medskip
\noindent\textbf{Proposition.}
Let $M$ be a connected loopless planar multigraph with maximum multiplicity
at most two and maximum degree $d$. Then $\chi'(M)\le d+1$ except for the
doubled triangle and the triangular bipyramid with all six edges from its
apices to its rim doubled. These have $(d,\chi')=(4,6)$ and $(6,8)$,
respectively.

\smallskip
\noindent\emph{Proof.}
The Goldberg--Seymour theorem~\cite{src3} gives
\[
 \chi'(M)\le\max\left\{d+1,\ 
  \max_{\substack{S\subseteq V(M)\\ |S|\ge3\text{ odd}}}
   \left\lceil\frac{2|E(M[S])|}{|S|-1}\right\rceil\right\}.
\]
If $M$ has fewer than three vertices, its edges can all receive distinct
colours. Otherwise consider an odd set $S$ of size $s\ge3$, put
$m=|E(M[S])|$, and suppose $2m/(s-1)>d+1$. The degree sum gives
$2m\le ds$. Planarity of the underlying simple graph and the multiplicity
bound give $m\le 2(3s-6)$. Thus $s\le d\le10$, leaving four orders.

For $s=3$ we have $m\le6$. At $d=3$ the degree bound gives $m\le4$, and
at $d\ge5$ the density is at most $d+1$. For $d=4$, the only 
possibility is the triangle with all three edges doubled.

For $s=5$, the degree bound gives $m\le12$ when $d=5$, and the planar
bound gives $m\le18$ when $d\ge8$. For $d=7$, the underlying graph on
$S$ has a missing pair. Both endpoints have at most three neighbours in
$S$ and so have degree at most six there. Thus $2m\le 2\cdot6+3\cdot7=33$,
which gives $m/2\le8$. The remaining possibility is $d=6$ and $m=15$.
All five vertices then have degree six in $M[S]$. The endpoints of a
missing pair must each be joined by two edges to each of the other three
vertices. Each of those three needs two more incident edges, forcing an
ordinary triangle on them.

For $s=7$, the degree bound gives $m\le24$ at $d=7$, and the planar
bound gives $m\le30$ at $d\ge9$. At $d=8$ we would need $m=28$,
making $M[S]$ 8-regular. Its simple support has minimum degree four
and hence has either 14 or 15 edges. If it has 15, its degrees above four
are six at a single vertex or five at two vertices. Every support edge
incident with a vertex of support degree four is doubled. A vertex of
support degree at least five needs at least two incident edges of
multiplicity one, yet has at most one other vertex of support degree
above four to which they could go. If the support has 14 edges, it is
4-regular and its complement is $C_7$ or $C_3\cup C_4$. In the second case
the support contains $K_{3,4}$. The complement of $C_7$ is connected,
has no bridges, and has just seven triangles (the independent triples
of $C_7$). A planar embedding would have nine faces and total face length
28, giving at least eight triangular faces, a contradiction.

For $s=9$ we have $d\in\{9,10\}$. At $d=9$ the degree bound gives
$m\le40$, and at $d=10$ the planar bound gives $m\le42$.
In both cases $m/4\le d+1$.

Both exceptional induced subgraphs found above are $d$-regular, so
connectedness forces them to be the whole multigraph. Each colour is a
matching, giving lower bounds of six and eight from their edge counts.
The displayed inequality gives matching upper bounds. \hfill$\square$

Thus this model can attain the proposed $D+2$ only at $D=4$ and $D=6$.
The conclusion uses the assumption that all cyclic conflicts come from the
selected faces. Additional facial conflicts in a general polyhedral graph
can change the chromatic number.

\section{Subdivisions of a plane core}

Borodin conjectured $\chi_c(G)\le\lfloor 3D/2\rfloor$ for every plane graph. Jendrol' and Soták showed that it suffices to consider subdivisions of simple $3$-connected plane graphs \cite{src7}. At $D=5$, their reduction also shows that the Borodin and Plummer--Toft cases are equivalent. In a subdivision, an added vertex lies on two faces that each have at most five vertices and that share at least three vertices, including both ends of its original edge. It has at most $5+5-3-1=6$ cyclic neighbours. A cyclic seven-colouring of the core therefore extends greedily.

Let $R$ be a simple $3$-connected plane graph, and let $G$ be obtained by
subdividing its edges arbitrarily. Identify corresponding faces of the two
embeddings. Write $D$ for the maximum face size of $G$, $c=\chi_c(R)$, and
\[
L=\max_f \bigl(|V(\partial_G f)|-|V(\partial_R f)|\bigr).
\]
Thus $L$ is the largest number of subdivision vertices on any one face.
We prove
\begin{equation}\label{c-eq:subdivision-bound}
\chi_c(G)\le
\max\left\{\left\lfloor\frac{3D}{2}\right\rfloor,
             c+\left\lceil\frac{5L}{4}\right\rceil\right\}.
\end{equation}

\noindent\textit{Proof.}
Fix a cyclic $c$-colouring of $R$. Following Jendrol' and Sot\'ak
\cite{src7}, form a loopless multigraph $S$ on the faces. Each subdivision
vertex gives one edge joining its two incident faces. Consequently
$\Delta(S)=L$, and a proper edge-colouring of $S$ with fresh colours gives
a cyclic colouring of the subdivision vertices. We will first reuse some
of the $c$ colours on selected edges of $S$.

If $L=0$ then $G=R$, and the assertion holds. Otherwise let $K$ be the
right-hand side of \eqref{c-eq:subdivision-bound}, and put $q=K-c$. In particular,
$q\ge\lceil5L/4\rceil\ge L+1$. Call a triple $T$ of vertices of $S$
heavy if the number $M_T$ of edges inside it, counted with multiplicity,
exceeds $q$. All three pairs of a heavy triple have positive multiplicity,
since the edges touching its third vertex number at most $L$.

Heavy triples are vertex-disjoint. If two triples shared the pair $a,b$,
the sum of their edge counts would be at most $d_S(a)+d_S(b)\le 2L$,
although both exceed $q\ge L$. If they shared just $a$, write
$d_T(a)$ for the number of edges of $S[T]$ incident with $a$.
The internal degrees of the other two vertices sum to
$2M_T-d_T(a)\le 2L$. Each triple therefore uses more than
$2q-2L$ edges at $a$. Together they would use more than
$4q-4L\ge L$, again impossible.

Fix a heavy triple $T$. Let $h$ be the number of original colours appearing
on at least two of its three faces. Counting incidences with those faces yields
\[
2M_T+2h\le 3D.
\]
Indeed, each of the $M_T$ subdivision vertices is counted twice, and each
of the $h$ original colours contributes at least two original
vertex--face incidences. Hence $M_T+h\le\lfloor3D/2\rfloor\le K$, so at
least $M_T-q$ original colours appear on at most one face of $T$. Choose
$M_T-q$ such colours. For each, choose a pair of faces of $T$ on neither
of which it appears, and colour one edge on that pair. Distinct edges
can always be chosen, because every pair has multiplicity at least
$M_T-L\ge M_T-q$. The assignments are compatible within $T$, since
they use distinct colours, and between triples, since their face sets
are disjoint.

Delete the edges just coloured to form $S'$. Every triple spans at most
$q$ edges of $S'$. For every odd set $U$ of $s\ge5$ vertices, the
degree bound gives
\[
  \frac{2|E(S'[U])|}{s-1}\le\frac{sL}{s-1}\le\frac{5L}{4}\le q.
\]
The Goldberg--Seymour theorem \cite{src3} bounds the chromatic index of a
loopless multigraph by the maximum of its maximum degree plus one and the
ceilings of these ratios over all odd vertex sets of size at least three.
Since $\Delta(S')+1\le L+1\le q$, we can finish with $q$ fresh colours.
The resulting cyclic colouring uses at most $c+q=K$ colours.
\hfill$\square$

\paragraph{A fixed core.} Since $L\le D-3$, inequality \eqref{c-eq:subdivision-bound} implies Borodin's bound for every subdivision of a fixed $R$ once $D$ is sufficiently large, regardless of how unevenly the added vertices are distributed among its edges.

\paragraph{Pentagonal faces.}
If every face of $R$ is a pentagon, then $c\le8$ by
Borodin, Sanders and Zhao \cite{src2}, and $L=D-5$. In particular, every
such subdivision satisfies Borodin's conjecture for odd $D\ge9$.
To check the rounding, write $D=2m+1$ with $m\ge4$. Then
\[
\left\lfloor\frac{3D}{2}\right\rfloor-8
   =3m-7\ge \frac{5m-10}{2}=\frac{5L}{4}.
\]
The left side is an integer, so it is also at least $\lceil5L/4\rceil$.
Jendrol' and Sot\'ak proved the even-$D$ assertion for this family
\cite[Corollary~2]{src7}. The only maximum face sizes left by these two results for subdivisions of pentagulations are five and seven.

\paragraph{Finite search.} The finite search enumerated the simple polyhedra with at most twelve vertices, computing the exact cyclic chromatic numbers of each graph and its dual. This covers all polyhedra with at most twelve vertices or at most twelve faces. None exceeded $D+2$. On at most twelve vertices none attained $D+2$ for $D\ge5$ either, so $G_5$ has the minimum possible order for equality at $D=5$. At order twelve the enumeration totalled $6{,}384{,}634$ graph types, in agreement with \href{https://oeis.org/A000944}{OEIS A000944}. The accompanying code includes the counts and independent checks of both examples.
\endgroup

\par\needspace{9\baselineskip}\phantomsection\pdfbookmark[0]{References}{refs}\end{document}